\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{iftex}\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage{amsmath,amssymb}
\usepackage[sc]{mathpazo}
\usepackage[scaled=0.91]{helvet}
\usepackage[margin=1.06in,top=1.02in,bottom=1.05in,headheight=23pt,
            headsep=17pt,footskip=32pt]{geometry}
\usepackage{microtype,fancyhdr,xcolor}
\usepackage{tikz}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{navy}{HTML}{16486C}
\definecolor{copper}{HTML}{A24416}
\definecolor{tealcurve}{HTML}{087565}
\definecolor{ink}{HTML}{18293D}
\definecolor{accent}{HTML}{086661}
\definecolor{quiet}{HTML}{4F6270}
\definecolor{linecolor}{HTML}{C1CDD0}
\definecolor{rust}{HTML}{B24B1B}
\definecolor{berry}{HTML}{804274}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,
  pdftitle={Simple Venn diagrams from congruent convex curves and polygons},
  pdfauthor={Joshua Wicoff},
  pdfsubject={Mathematics preprint, version 1.0, prepared with AI assistance}}
\renewcommand{\headrulewidth}{0.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{linecolor}\leaders\hrule
  height\headrulewidth\hfill}}
\newcommand{\pagefoot}{%
  \fancyfoot[L]{\sffamily\small\color{quiet}Open Inquiry\enspace\textperiodcentered\enspace Preprint v1.0\enspace
                \textperiodcentered\enspace 26 December 2026}%
  \fancyfoot[R]{\sffamily\bfseries\color{ink}\thepage}}
\pagefoot
\fancypagestyle{opening}{\fancyhf{}\renewcommand{\headrule}{}\pagefoot}
\newcommand{\parthead}[2]{%
  \par\addvspace{7pt}\pdfbookmark[1]{#2}{part#1}%
  {\sffamily\bfseries\fontsize{15}{18}\selectfont\color{ink}%
   {\color{accent}#1}\enspace #2\par}\nobreak\vspace{1pt}}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\real}{\operatorname{Re}}
\newcommand{\imag}{\operatorname{Im}}
\newcommand{\angles}{\mathbb{R}/2\pi\mathbb{Z}}
\begin{document}
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{4pt plus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 1pt}
\thispagestyle{opening}
\pdfbookmark[0]{Simple Venn diagrams from congruent convex curves and polygons}{paper}
{\sffamily\bfseries\color{ink}\fontsize{20}{24}\selectfont
 Simple Venn diagrams from congruent\\convex curves and polygons\par}
{\sffamily\large Joshua Wicoff\enspace{\color{accent}\textperiodcentered}\enspace
 Independent Researcher\par}
\vspace{4pt}

{\small\sffamily\color{quiet}Mathematics preprint \enspace\textperiodcentered\enspace Version 1.0 \enspace\textperiodcentered\enspace 26 December 2026 \enspace\textperiodcentered\enspace No peer review}

\lead{Abstract} For each positive integer $n$ we construct a simple Venn diagram from $n$ rotations and translations of one smooth, strictly convex plane curve. For $n\ge2$ a second construction uses a single convex polygon with at most $2^{n-1}+8n-1$ sides and rational data. Each of the $2^n$ strict membership regions is nonempty and connected. Both constructions preserve the cyclic order of crossings along each curve in Bálint Csanády's cosine VennFan, related to A.\,W.\,F. Edwards' cogwheels. The geometric step is to encode different local crossing patterns on a single boundary while preventing extra intersections elsewhere. An exact example with eight copies of a 191-gon has 254 crossings and 256 regions.

\lead{Problem} ``For every $n$, is there a convex Venn diagram made from congruent curves?''
See \emph{A Survey of Venn Diagrams}, \href{https://www.combinatorics.org/files/Surveys/ds5/ds5v2-2001/VennOpenEJC.html}{Ruskey (March 2001)}, penultimate problem, and
\href{https://www.combinatorics.org/files/Surveys/ds5/VennOpenEJC.html}{Ruskey and Weston (June 2005)}, \emph{Geometric Problems}, item~1.

\lead{Definitions} For $i\in[n]=\{1,\ldots,n\}$ let $K_i$ be the closed region bounded by a plane Jordan curve $C_i$. For $S\subseteq[n]$ define the strict region
\[
  U_S=\left(\bigcap_{i\in S}\operatorname{int} K_i\right)
      \cap\left(\bigcap_{j\notin S}(\mathbb R^2\setminus K_j)\right).
\]
Under the \href{https://www.combinatorics.org/files/Surveys/ds5/VennWhatEJC.html}{survey definition} and \href{https://www.combinatorics.org/files/Surveys/ds5/VennFootEJC.html}{notes 2 and 12},
a Venn diagram requires all $2^n$ open sets $U_S$ to be nonempty and connected, including the unbounded $U_\varnothing$. Pairwise intersections of curves must be finite. This excludes shared arcs. No boundary point can join parts of a region. The diagram is \emph{convex} if each $K_i$ is convex and \emph{simple} if no point lies on three curves. For smooth curves a meeting is \emph{transverse} if the tangent lines are distinct.

\lead{Theorem A} \emph{For every positive integer $n$ there exists a smooth ($C^\infty$) Jordan curve of positive curvature bounding a strictly convex body such that $n$ copies of this one curve by rotations and translations form a simple Venn diagram. All meetings are transverse.}

\lead{Theorem B} \emph{For every $n\ge2$, one convex polygon with at most $2^{n-1}+8n-1$ sides admits $n$ directly congruent copies forming a simple Venn diagram. Each contact is a transverse crossing in the interiors of two edges. The vertices, rotation matrices and translations can all be rational.}

The shape may depend on $n$. We use only rotations and translations, without imposing a symmetry on the whole family. We make no claim of optimality for the number of sides.

{\small\color{quiet}Research directed by Joshua Wicoff. OpenAI GPT models developed the constructions and drafted the proofs. Details appear in Section~9.}

\newpage
\parthead{1}{From orders to regions}

A circle suffices for Theorem A at $n=1$. Fix $n\ge 2$. Consider convex bodies with the origin in their interiors. List labels by decreasing boundary radius $r_i(\theta)$ on each ray, with $\theta\in\angles$. Assume continuous radii whose only ties are finitely many adjacent exchanges, one pair at a time. The first $k$ labels form the rank-$k$ \emph{prefix}, taken as a set.

For $0<|S|=k<n$, the admissible distances on a ray are exactly
\[
 L_S(\theta)=\max_{j\notin S}r_j(\theta)
       \ <\ r\ <\
 H_S(\theta)=\min_{i\in S}r_i(\theta).
\]
On a tie-free ray the gap is positive exactly for the rank-$k$ prefix. A tie in positions $k,k+1$ closes that gap. Any other swap preserves it, even on the tied ray.

If each nonempty proper subset occurs in exactly one cyclic run, its directions therefore form one nonempty open arc. At a cut without ties, the last and first sectors join across the cut ray. The arc is proper since other sets of size $k$ occur. The bounds $L_S,H_S$ are continuous, so radial segments to their midpoint and paths along the midpoint graph connect $U_S$.

The full intersection is convex and contains the origin. All sufficiently distant points are exterior. Two exterior points can move out along their rays to a circle enclosing them and all the bodies, then join along it.

\lead{A second criterion} For the polygon proof it is convenient to count faces. Suppose the boundary union is connected, the only contacts are $X=2^n-2$ transverse double crossings, and each subset has a witness off all boundaries. Suppress degree-two corners. The resulting connected plane multigraph has $X$ vertices and $2X$ edges. Euler's formula gives $X+2=2^n$ faces, including the unbounded face. Membership is constant on each face. Since every label occurs, each occupies exactly one face.

Counting alone cannot replace the witnesses. Even $2^n$ faces could include two components with the same label and omit another. The finite checks in Section~7 illustrate this distinction.

\lead{Proof structure} Section~2 constructs the common sequence of exchanges. Sections~3 and~4 implement it on rays. Sections~5 and~6 implement it with upper and lower graphs in vertical strips. These arguments are independent after Section~2. Section~7 supplies finite data. Section~8 compares the order with earlier work.

The proofs use labels $1$ through $n$. In the executable certificate and its tables, index $j$ corresponds to label $j+1$. We state the conversion again where the data enter. The event count $s_n$ and the polygon parameter $c_n$ refer to the same cut in different units.

\newpage
\parthead{2}{A cycle with a cut at the reverse order}
Write $k$ for the swap of \emph{positions} $k$ and $k+1$, starting at position one. This changes just the rank-$k$ prefix. At a fixed rank, a run is a maximal block of consecutive orders with unchanged prefix.

\lead{Open path} On any ordered list of length $m$ perform the word $P_m$ given by
\[
  P_1=(),\qquad
  P_m=(P_{m-1}+1)\,(1,2,\ldots,m-1)\,\rev(P_{m-1}).
\]
Juxtaposition means concatenation, $+1$ raises every swap index by one, and $\rev$ reads a word backwards. On a list $(a,B)$ first run the smaller path on $B$ with $a$ fixed in front. Next move $a$ all the way to the end. Finally undo the smaller path with $a$ fixed last. This restores the original order of $B$, so the endpoint is $(B,a)$.

\lead{The cut} Let $p_m$ be the length of $P_m$. The reversed list occurs after $s_m$ swaps, where
\[
  p_1=s_1=0,\qquad p_m=2p_{m-1}+m-1,\qquad s_m=p_m-s_{m-1}.
\]
Indeed, by induction the smaller path reaches the reversal of $B$ after $s_{m-1}$ steps. While undoing the smaller path, we meet this order of $B$ with $s_{m-1}$ swaps left and $a$ last. This is the reversal of $(a,B)$. A visit may be at an endpoint.

\lead{One run per subset} Induct on $m$, allowing empty and full prefixes as constant runs. Fix $1\le k<m$. Split $P_m$ at the swap moving $a$ from position $k$ to $k+1$. Before it the rank-$k$ sets are $\{a\}\cup T$, with $T$ running through the rank-$(k-1)$ prefixes of the smaller path. After it they are the rank-$k$ prefixes of that path in reverse order. While $a$ moves, the relative order of the other labels stays fixed, so its other moves merely extend the runs bordering the split. These two lists partition the $k$-sets by membership of $a$, giving one run per set by induction.

\lead{Closure} Append $(m-1,\ldots,1)$ to return $a$ to the front. At every proper rank the return changes the prefix just once, restoring the initial set. Its final and initial runs join around the circle. For $m=n$ start at $1,\ldots,n$. Each rank $k$ changes once per cyclic run, so the cycle has $\sum_{k=1}^{n-1}\binom nk=2^n-2$ swaps. Cut after $s_n$ swaps to get a path to the reverse and a path back. Each pair of labels must exchange on both paths, even when $n=2$.

\lead{Four labels} Here $P_3=2121$ and $P_4=(3232)(123)(1212)$. Since $p_4=11$ and $s_3=3$, the cut comes after swap 8, during the last stage. The numbers above the tracks are swap positions. The two dashed lines mark the cut and the end of $P_4$.

\begin{center}
\begin{tikzpicture}[x=0.375in,y=0.26in,track/.style={line width=1.45pt,line join=round,line cap=round},
    every node/.style={font=\sffamily\small,text=ink}]
  \foreach \x in {0,...,14}{\draw[linecolor!70,line width=0.32pt] (\x,-0.25)--(\x,3.25);}
  \foreach \k [count=\x from 0] in {3,2,3,2,1,2,3,1,2,1,2,3,2,1}
    \node at (\x+0.5,3.79) {\k};
  \draw[accent,densely dashed,line width=0.8pt] (8,-0.55)--(8,4.16);
  \draw[quiet,densely dashed,line width=0.65pt] (11,-0.55)--(11,4.16);
  \draw[track,ink] (0,3) -- (1,3) -- (2,3) -- (3,3) -- (4,3) -- (5,2) -- (6,1) -- (7,0) -- (8,0) -- (9,0) -- (10,0) -- (11,0) -- (12,1) -- (13,2) -- (14,3);
  \draw[track,accent] (0,2) -- (1,2) -- (2,1) -- (3,0) -- (4,0) -- (5,0) -- (6,0) -- (7,1) -- (8,1) -- (9,2) -- (10,3) -- (11,3) -- (12,3) -- (13,3) -- (14,2);
  \draw[track,rust] (0,1) -- (1,0) -- (2,0) -- (3,1) -- (4,2) -- (5,3) -- (6,3) -- (7,3) -- (8,2) -- (9,1) -- (10,1) -- (11,2) -- (12,2) -- (13,1) -- (14,1);
  \draw[track,berry] (0,0) -- (1,1) -- (2,2) -- (3,2) -- (4,1) -- (5,1) -- (6,2) -- (7,2) -- (8,3) -- (9,3) -- (10,2) -- (11,1) -- (12,0) -- (13,0) -- (14,0);
  \foreach \lab/\y/\col in {1/3/ink,2/2/accent,3/1/rust,4/0/berry}{
    \node[anchor=east,text=\col] at (-0.03,\y) {\bfseries\lab};
    \node[anchor=west,text=\col] at (14.03,\y) {\bfseries\lab};}
  \node at (0,-1) {1234};
  \node[text=accent] at (8,-1) {\bfseries 4321};
  \node at (11,-1) {2341};
  \node at (14,-1) {1234};
\end{tikzpicture}
\end{center}
At rank two the successive runs are $12,14,13,34,24,23,12$, writing $ij$ for the set $\{i,j\}$. The two occurrences of $12$ are one cyclic run.

\newpage
\parthead{3}{Encoding both paths in a single function}
The radial component of a horizontal translation is proportional to $\cos\theta$. Accordingly, put $a_i=(n+1)/2-i$ and $b_i(\theta)=a_i\cos\theta$. These functions have the initial order on the right semicircle and the reverse order on the left. Their only ties occur at the vertical directions
\[
 V=\{\pi/2,3\pi/2\}.
\]
We will resolve the ties by prescribing a different correction for each label, then encode all these corrections in one periodic function.

\lead{Resolving the ties} Let $J$ consist of the two closed intervals of small half-width $\delta$ about $V$. Construct smooth $g_i$ equal to $b_i$ off $J$. In increasing angle, put the path to the reverse order in the first interval and the path back in the second.

In the middle half of each interval use descending levels $\delta a_1,\ldots,\delta a_n$, assigned to labels in their incoming order. Divide this middle half into equal slots, one per swap in the corresponding path. In its slot exchange the designated adjacent levels by linear interpolation in a common smooth weight $\sigma(u)$, keeping the other levels fixed. Here $u$ runs linearly from zero to one, and
\[
 \sigma(u)=\frac{\eta(u)}{\eta(u)+\eta(1-u)},\qquad
 \eta(u)=
 \begin{cases} e^{-1/u}&u>0,\\ 0&u\le 0.\end{cases}
\]
The weight is flat at both ends. On $(0,1)$ its log ratio $\log(\sigma/(1-\sigma))=1/(1-u)-1/u$ has positive derivative. The moving difference in incoming order is $\delta(1-2\sigma(u))$. It vanishes simply at mid-slot. The moving levels stay between their two starting heights, so neither meets a stationary level.

On each outer quarter blend the baselines into the corresponding end levels, using the same weight for every label with $u$ increasing from the outer edge to the inner edge. Both lists have the same strict order there, so the blend preserves it. Flatness gives smooth joins. The corrections $d_i=g_i-b_i$ are supported in $J$ and tend uniformly to zero as $\delta$ shrinks, since both the baselines on $J$ and the chosen levels do.

\lead{Rotating the corrections} Fix angles $\alpha_i$ distinct modulo $\pi$, for example $\alpha_i=(i-1)\pi/n$. Define
\[
 f(t)=\sum_{j=1}^n d_j(t+\alpha_j),\qquad
 F_i(\theta)=b_i(\theta)+f(\theta-\alpha_i).
\]
The sets $J-\alpha_j$ have distinct centers modulo $\pi$, so for small $\delta$ they are pairwise disjoint. Hence $\|f\|_\infty\le\max_j\|d_j\|_\infty$. In copy $i$, term $j$ is supported in $J+\alpha_i-\alpha_j$. Only $j=i$ can act on $J$, so $F_i=g_i$ there.

Outside $J$ a correction can occur only within $\delta$ of the finite set
\[
 W=\bigcup_{i\ne j}(V+\alpha_i-\alpha_j).
\]
As $W$ misses $V$, the baseline gaps $|b_i-b_j|$ for $i\ne j$ have a common positive lower bound on a fixed closed neighborhood of $W$ disjoint from $V$. Different copies may receive corrections simultaneously, but each pairwise difference changes by at most $2\|f\|_\infty$. Choose $\delta$ small enough that all such directions lie in this neighborhood and the change is smaller than the bound. Thus the $F_i$ realize exactly the planned swaps. Now fix $\delta$ and $f$.

\newpage
\parthead{4}{Exact rigid motions and stability}
Identify the plane with $\mathbb C$. With $n$ and $\delta$ fixed, $f$ has bounded derivatives. For small $\varepsilon>0$ take the single curve
\[
  \gamma(t)=\rho(t)e^{\ii t},\qquad \rho(t)=1+\varepsilon f(t).
\]
As $\varepsilon\to0$, $\rho\to1$ in $C^2$. Thus $\rho>0$, the curve is embedded and regular, and its tangent angle is
\[
  t+\arg\big(\rho'(t)+\ii\rho(t)\big).
\]
The argument in the upper half-plane is periodic and tends to $\pi/2$ in $C^1$. Hence the tangent angle has positive derivative and gains $2\pi$ per turn, giving positive curvature. Each nonzero linear projection has just one maximum and one minimum and is strictly monotone between them. A line at an intermediate value cuts the curve twice transversely, enclosing a single open chord, and an extreme line touches it once. Hence the enclosed body is strictly convex.

Rotate $\gamma$ through $\alpha_i$, then translate by $\varepsilon a_i$ along the real axis. All copies enclose zero since the original body contains the disk of radius $\min\rho\to1$ about zero and the translations tend to zero. With $t$ now the angle after rotation and before translation, the boundary point is
\[
 \begin{aligned}
 z_i(t,\varepsilon)&=(1+\varepsilon f(t-\alpha_i))e^{\ii t}+\varepsilon a_i
                    = e^{\ii t}(1+\varepsilon h_i(t)),\\
 h_i(t)&=f(t-\alpha_i)+a_i e^{-\ii t}.
 \end{aligned}
\]

\lead{The inverse ray map} For small $|\varepsilon|$ the factor $1+\varepsilon h_i$ lies in the right half-plane. The angle has a smooth lift
\[
 \Phi_i(t,\varepsilon)=t+\arg(1+\varepsilon h_i(t)),\qquad
 \partial_t\Phi_i=1+\imag\frac{\varepsilon h_i'(t)}{1+\varepsilon h_i(t)}.
\]
Its derivative tends uniformly to one. Since the lift gains $2\pi$ per turn, it has a global inverse $t=T_i(\theta,\varepsilon)$, jointly smooth by the implicit function theorem. The angle correction tends uniformly to zero, so $T_i-\theta\to0$ and $\partial_\theta T_i=1/\partial_t\Phi_i(T_i,\varepsilon)\to1$ uniformly.

Let $r_i(\theta,\varepsilon)=|z_i(T_i,\varepsilon)|$. Rationalizing gives the exact identity
\[
 \frac{r_i-1}{\varepsilon}
  =\frac{2\real h_i(T_i)+\varepsilon|h_i(T_i)|^2}{|1+\varepsilon h_i(T_i)|+1}
  \ \xrightarrow[\varepsilon\to0]{C^1}\ F_i(\theta).
\]
Indeed the fraction on the right extends smoothly to $\varepsilon=0$ with value $\real h_i(\theta)=F_i(\theta)$. Compactness gives uniform convergence also after one angular derivative. The support intervals themselves need not be fixed by the angle change.

\lead{Persistence} Choose a small closed interval about each tie inside its slot. The designated difference has opposite endpoint signs and derivative of fixed sign bounded away from zero there. All other differences stay away from zero there, as do all differences on the compact complement of the interval interiors. By $C^1$ convergence, one sufficiently small positive $\varepsilon$ preserves all these signs and derivative conditions for the normalized radii. The normalization preserves order. Strict monotonicity gives one crossing per interval, and comparisons with every third label preserve the rank. There are no other meetings.

At a common radius $r>0$, the tangents to $r_i e^{\ii\theta}$ and $r_j e^{\ii\theta}$ have determinant $r(r_i'-r_j')\ne0$, with primes denoting angular derivatives. Thus contacts are transverse, finite and free of triples. At angle zero the order is $1,\ldots,n$. Sections~1 and~2 give all required regions.\hfill$\square$

\newpage
\parthead{5}{A polygon construction by folding concave graphs}

We use only the exchange sequence of Section~2. Here and in Section~6, heights are ordered from largest to smallest in the outward direction. The first $r$ labels form the rank-$r$ prefix. We use new functions $f_i$ and a horizontal parameter $u$.

We realize the open path by continuous piecewise linear graphs with knots only at integers. Begin with the zero function on $[0,1]$ and $h=0$. Suppose there are $k-1$ concave rows $f_i$ on $[0,L]$ with slope magnitudes at most $h$. The first is a line of slope $-h$ and it alone finishes with that slope. Set
\[
\begin{aligned}
 b_i(u)&=f_i(u)+hu,\qquad A=\min_i b_i(L)-1,\\
 H&=2\max\{h,\max_i b_i(L)-A\}+1.
\end{aligned}
\]

On $[0,2L]$ prepend the line $A+H(L-u)$ to the rows
\[
b_i\bigl(L-|L-u|\bigr).
\]

Renumber from 1 and replace $h$ by $H$. Before the fold the tilted slopes are nonincreasing in $[0,2h]$. Afterwards they occur in reverse order with opposite signs. Since $H>2h$, the rows remain concave with slope magnitudes at most $H$, and only the new line finishes with slope $-H$. All integer samples remain integral.

\textbf{Why the exchanges are simple.} Inductively the old crossings are off the integers and more than $1/2$ from either end. Tilting preserves their order and reflection replays it backwards. At $L-1/2$ the new line exceeds every $b_i(L)$, so it is higher throughout the preceding interval as well. At $L$ it is below all rows. On the intervening half-unit the tilted old graphs are straight, nondecreasing and strictly ordered. The new line crosses each once at distinct noninteger times, between neighbors. It stays below after the fold since $H>2h$. These crossings have the same end margins, even for $L=1$. The induction starts with no crossings.

\textbf{Bends and cut.} Only the old first row reaches the fold with tilted slope zero. Every earlier bend is duplicated. Thus the open bend count satisfies
\[
B_1=0,\qquad B_k=2B_{k-1}+k-2=2^{k-1}-k.
\]

At size two the rows are $2-3u$ and 0. Their order is reversed at $c_2=1$, with no bend. At each subsequent size put $c_k=2L-c_{k-1}$. Reflection places the old reversal there with the new first label last. This gives an interior, bend-free reversal at every size.

\textbf{Return.} At final size $n$ put $U=2^{n-1}$ and $W=U+1$. Extend row 1 on its line to $W$. Join each row $i>1$ linearly from its value at $U$ to $f_1(W)-(i-1)$. The excesses $d_i=f_i(U)-f_1(U)$ are positive and strictly decreasing in $i$ by the final open order. The new slopes $-H-d_i-(i-1)$ are below all previous slopes and give a strict bend at $U$. These rows keep their mutual order and meet row 1 at
\[
u=U+\frac{d_i}{d_i+i-1},
\]
in strictly decreasing order of label, as required. There are now $U-1$ bends.

For the open path, reflection leaves the last $s_{k-1}$ exchanges to the right of $c_k$, so the number already completed there is $p_k-s_{k-1}=s_k$. This is the same cut as in Section~2.

\newpage

\textbf{Three labels.} On $[0,4]$ the rows are $23-11u$, 2 and $3\min(u,4-u)$. They end at $(-32,-33,-34)$ at 5. The cut is at $u=3$. The diagram tracks ranks in exchange order. The fractions give the exact parameters, with the exchanges drawn equally spaced for clarity.

\begin{center}
\begin{tikzpicture}[x=1.65cm,y=0.72cm,line cap=round,line join=round]
  \node[font=\small\sffamily,text=navy] at (1.5,3.42) {Upper chain};
  \node[font=\small\sffamily,text=navy] at (4.5,3.42) {Lower chain};
  \draw[gray!75,dashed] (3,-0.28) -- (3,3.12);
  \node at (0.5,2.68) {$\frac{2}{3}$};
  \node at (1.5,2.68) {$\frac{23}{14}$};
  \node at (2.5,2.68) {$\frac{21}{11}$};
  \node at (3.5,2.68) {$\frac{10}{3}$};
  \node at (4.5,2.68) {$\frac{113}{23}$};
  \node at (5.5,2.68) {$\frac{119}{24}$};
  \draw[navy,line width=1.15pt]
    (0,2) -- (0.17,2) -- (0.83,2) -- (1.17,2) -- (1.83,1) -- (2.17,1) -- (2.83,0) -- (3.17,0) -- (3.83,0) -- (4.17,0) -- (4.83,1) -- (5.17,1) -- (5.83,2) -- (6,2);
  \node[left] at (0,2) {$1$};
  \node[right] at (6,2) {$1$};
  \draw[copper,line width=1.15pt]
    (0,1) -- (0.17,1) -- (0.83,0) -- (1.17,0) -- (1.83,0) -- (2.17,0) -- (2.83,1) -- (3.17,1) -- (3.83,2) -- (4.17,2) -- (4.83,2) -- (5.17,2) -- (5.83,1) -- (6,1);
  \node[left] at (0,1) {$2$};
  \node[right] at (6,1) {$2$};
  \draw[tealcurve,line width=1.15pt]
    (0,0) -- (0.17,0) -- (0.83,1) -- (1.17,1) -- (1.83,2) -- (2.17,2) -- (2.83,2) -- (3.17,2) -- (3.83,1) -- (4.17,1) -- (4.83,0) -- (5.17,0) -- (5.83,0) -- (6,0);
  \node[left] at (0,0) {$3$};
  \node[right] at (6,0) {$3$};
  \node[below,font=\small] at (0,-.18) {$u=0$};
  \node[below,font=\small] at (3,-.18) {cut $u=3$};
  \node[below,font=\small] at (6,-.18) {$u=5$};
\end{tikzpicture}
\end{center}
\[
123\to132\to312\to\underbrace{321}_{u=3}\to231\to213\to123.
\]

Reading the top one and top two labels gives the cyclic singleton runs 1, 3, 2 and pair runs 12, 13, 23. The two bends of row 3 and one of row 2 will give a 27-gon.

\parthead{6}{Realization by a single polygon}

Write $c=c_n$. For $-1/2\le w\le1/2$ put
\[
\begin{aligned}
g_i^+(w)&=f_i\bigl(c(w+1/2)\bigr),\\
g_i^-(w)&=f_i\bigl(W-(W-c)(w+1/2)\bigr).
\end{aligned}
\]

Each of the two affine reparametrizations preserves concavity. The two lists start in identity order on the left and end reversed on the right. Reading the upper interval from left to right and the lower from right to left traces the whole cycle. Strict endpoint orders persist on one-sided neighborhoods, so each prefix run contains an open interval of strict orders in at least one drawing.

\textbf{The base.} Set $\theta=\pi/n$ and $\beta=\theta/2$. Take a regular $2n$-gon of circumradius one with a vertex at the top. Cut off each vertex one quarter of the way along its two incident sides. The top and bottom cuts span $[-a,a]$ at heights $\pm Y$. Use the rotations $R_i$ through $(i-1)\theta$ and translations $(t_i,0)$ given by
\[
a=\frac{\sin\theta}{4},\qquad Y=\frac{3+\cos\theta}{4},\qquad
 t_i=\frac{a(2i-n-1)}{8n}.
\]

The rotations preserve the base. Pulling back the top and bottom cuts by the rotations uses each of the $2n$ cuts exactly once.

\newpage
\textbf{Insert the profiles.} Let $G$ and $S$ bound the absolute values and absolute slopes of all profiles in $w$. Put $B=1+G+2S$. For each sign $\sigma=\pm1$, work in copy $i$ after rotation and translation. Join the two ends of the graph
\[
\bigl(aw,\ \sigma[Y+\lambda(B+g_i^\sigma(w))]\bigr)
\]
by straight segments to their respective old endpoints $(\pm a+t_i,\sigma Y)$. Pull the whole chain back by subtracting the translation and applying the inverse rotation. Keep the straight connectors between consecutive chains. This defines one master. Copy $i$ is its image under $x\mapsto R_i x+(t_i,0)$.

\textbf{Convexity.} Take $\lambda>0$ sufficiently small. Since $|t_i|<a/8$, each join has horizontal length between $3a/8$ and $5a/8$. The rise is at least $\lambda(1+2S)$, so in outward height the left slope exceeds $\lambda S/a$ and the right is below $-\lambda S/a$. All internal slopes lie strictly between them. Traverse the upper chains in increasing $i$ from left to right, then the lower chains in increasing $i$ from right to left, in their assigned coordinates. After removing straight subdivisions each chain turns strictly clockwise.

Number these chains by position $j=1,\ldots,2n$. Their flat directions are $-(j-1)\theta$ and the following connectors have directions $-(j-1)\theta-\beta$. As $\lambda$ decreases, all chain edges approach their own flat direction. Hence the edge directions decrease strictly through one turn, including the last join, in steps below $\pi$. Relative to any oriented edge, the signed distances to its line decrease and then increase back to zero, with a possible stationary step at the opposite direction. The first and last steps off that edge are strict. Thus every nonincident vertex lies strictly to its right and every edge is exposed.

\textbf{No extra contacts.} In each copy call the two boundary paths between the assigned upper and lower chains the sides. At zero rise they are translates of the same two graphs of $x$ over $[-Y,Y]$. Their Lipschitz constants are at most $\cot\beta$ since every side edge makes angle at least $\beta$ with the horizontal modulo $\pi$. At equal heights same-side points of distinct copies differ by at least $d=a/(4n)$. Opposite sides are farther apart since the base contains the rectangle spanned by the two cuts and the shift spread is below $a/4$. Comparing first at the height of $P$ gives, for any two such points on different copies,
\[
d\le |P_x-Q_x|+\cot\beta\,|P_y-Q_y|
   \le \frac{|P-Q|}{\sin\beta}.
\]

Every side point, including each join and endpoint, moves at most $\lambda(B+G)$ from its flat counterpart by linear interpolation and isometry. Require twice this bound to be less than $d\sin\beta$. Thus even the displaced profiles on the sides cannot meet. Except at the four assigned ends, every flat side vertex has vertical clearance at least $(1-\cos\theta)/2$ from the nearer strip edge, the drop to the next quarter cut. Make the displacement smaller than this too. All these inequalities hold simultaneously for sufficiently small positive $\lambda$ at fixed $n$. The open side paths then lie in $|y|<Y$, while the assigned chains have $|y|>Y$ except at their old ends. Their endpoints on each strip boundary are distinct.

For $i<j$ the left joins begin to overlap at $-a+t_j$, where $i$ has positive rise and $j$ has zero. At $-a/2$ the order still favors $i$. The difference is affine on the overlap. On the right, $j$ is higher both at $a/2$ and at $a+t_i$. This applies in outward height on both chains. The upper and lower chains lie on opposite sides of the strip. The central intervals coincide in each band, so no join can meet the interior of a central graph. Only the prescribed exchanges remain.

\newpage
\textbf{Faces.} By convexity all copies contain $[-a/2,a/2]\times[-Y,Y]$. Over the interior of this interval in $x$ the two graphs are the endpoints of each vertical section. A point strictly between consecutive outward heights belongs to exactly the bodies farther out. Thus every proper nonempty prefix has a strict witness. The origin and a sufficiently distant point supply the full and empty labels.

Every pair exchanges on the way to the reversal, so the boundary union is connected. Suppress degree-two corners. With $X=2^n-2$ as in Section~2, the embedded multigraph has $X$ vertices of degree four and $2X$ edges, hence $X+2=2^n$ faces including the unbounded one. Each strict region is a union of faces, since membership is locally constant off the boundaries. All labels occur, so each occupies exactly one face. In particular there is no bounded component of the all-outside label.

\textbf{Sides and rationality.} Each chain has two old ends and two graph ends. The cut adds no interior bend. The number of sides after suppression is
\[
4(2n)+(2^{n-1}-n)+(n-1)=2^{n-1}+8n-1.
\]

The result persists on an open neighborhood of this one master and its motions. Strict supporting inequalities, disjoint compact edge pairs, transverse interior crossings, separation of distinct sites and the finitely many chosen strict witnesses all persist. Approximate the master vertices and translations by rationals and the rotations by the dense rational unit pairs
\[
\left(\frac{1-t^2}{1+t^2},\frac{2t}{1+t^2}\right),\qquad t\in\mathbb Q.
\]

Form all images from the same approximated master. This proves Theorem B.\hfill$\square$

\parthead{7}{Eight rational copies}

\lead{Index convention} In this certificate we write $j=0,\ldots,7$ for the data index of mathematical label $j+1$. Use $F_j=f_{j+1}$ from Section~5. Bit $2^j$ records membership in copy $j$. Vertex and edge numbers also start at zero. The supplied tables and program use exactly this convention.

The following instance uses its own scale and rational directions. Take $U=128$, $W=129$, $c=85$ and final $H=13019461$. Set $t_j=2j-7$ and let $R_j$ use the rational unit pair above with parameter $K_j/100000$, where
\[
K=(0,19891,41421,66818,100000,149661,241421,502734).
\]

Put $h_j(u)=1000+(10^{10}+F_j(u))/10^{12}$. List all top chains and then all bottom chains, each group in decreasing order of label. For each chain apply the inverse rotation to every point in the following list, in which the translation has already been subtracted.

\newpage
\textbf{Top.} Start at $(100,1000)$, take the following points for integers $u$ from 85 down to 0, then end at $(-100,1000)$.
\[
\bigl(-75+150u/85-t_j,\ h_j(u)\bigr).
\]

\textbf{Bottom.} Start at $(-100,-1000)$, use integers $u$ from 129 down to 85, then end at $(100,-1000)$.
\[
\bigl(-75+150(129-u)/44-t_j,\ -h_j(u)\bigr).
\]

Retain both ends of each sampled graph and remove internal samples with zero second difference. Connect successive chains cyclically. This is the counterclockwise listing of a 191-gon. Apply $R_j$ followed by $(t_j,0)$ to obtain copy $j$.

\lead{Checking the certificate} The exact verifier tests every supporting line and all 1,021,468 cross-copy segment pairs. The 166 top and 88 bottom crossings are proper, with no other contacts. Every pair meets. At each crossing the strictly containing third bodies, together with either, both or neither of the two incident bodies, give four local labels by transversality. Collecting these labels gives all 256 subsets. Euler's count in Section~1 proves connectedness again. This computation uses the displayed data at their actual scale and plays no part in the general proof.

The cut at $c_8=85$ lies after $s_8=166$ exchanges. Of the remaining 88 exchanges, seven close the open path. The numbers of crossings with $0,1,\ldots,6$ strictly containing third bodies are, respectively,
\[
 8,\quad 28,\quad 56,\quad 70,\quad 56,\quad 28,\quad 8.
\]
These counts add to 254. The checker uses exact integer arithmetic on rational coordinates. It reconstructs the polygon from the folded rows and compares it with the raw input before counting.

\lead{Controls} The supplied files label the displayed example B. In A one vertex changes. It still gives 256 faces, but mask 95 is absent and mask 143 occurs twice. In C two vertices change. All masks are present, but mask 128 has two components. C has 253 proper crossings and two corner contacts. Neither control is a Venn diagram under the definition on page~1.

\lead{Reproduction} In the accompanying archive, run \texttt{node venn8.js}. The input, crossing records, face multiplicities and tests are included. No external data or floating-point tolerances enter this certificate. The eight-copy files use zero-based indices throughout. No numerical calculation is needed to prove either theorem.

\newpage
\parthead{8}{The earlier crossing order}

Bálint Csanády's \href{https://arxiv.org/html/2601.06980v1}{cosine VennFan} (arXiv:2601.06980v1, equations (3)--(5) and (8), Figure~10(b), Section~3.2) is identified by its author with Edwards' cogwheels. Use the unshaped baseline $p=1$, $b=1/2$ in that figure, with a common amplitude factor strictly between zero and one. Reverse the strip by $x=4\pi-2u$ and remove the common offset and positive factor. Returning to labels $1,\ldots,n$, the profiles at $q=1/2$ are
\[
y_i=q^{i-1}\cos(2^{i-1}u)\quad(1\le i<n),\qquad
y_n=0,\qquad 0\le u\le\pi.
\]

For the comparison let $0<q\le1/2$. At 0 the order is identity. At $2\pi/3$ every cosine equals $-1/2$, giving the reversal. At $\pi$ label 1 is last and the suffix is restored. The straight closing segment of label 1 meets the other profiles at distinct radii on the seam, from inside to outside in exactly the return order. The last curve is a circle, so the original drawing uses different shapes.

\textbf{No triple during the comparison.} For $i<j<n$ put $m=2^{j-i}$. In a half-wave of the slower cosine with zero $z$, equality requires
\[
w=2^{j-1}|u-z|,\qquad \sin(w/m)\le 1/m.
\]

The chord bound on $[0,\pi/2]$ gives $w<\pi/2$. The faster cosine is at an extremum at $z$, so its sign selects one side. There $\sin(w/m)=q^{j-i}\cos w$ has a unique simple root by monotonicity and the endpoint signs. At the root strict concavity gives $\sin(w/m)>\sin(w)/m$, hence $w<\pi/4$. Thus $|y_j|>q^{j-1}/2$, excluding every later label. Meetings with the zero row are simple cosine zeros.

\textbf{Identification.} For fixed $n$ and sufficiently small $q$, label 1 passes all other labels near $\pi/2$. Suffix crossings stay away because they approach zeros of higher frequencies, none at $\pi/2$. The suffix runs the smaller family scaled by $q$ at $2u$ on the first half and at $2\pi-2u$ on the second. This is precisely the open path of Section~2. The reverse parameter on the second half sends $2\pi/3$ to itself, so the cut has the same recursive position as the bend-free cut of Section~5, starting with one exchange before the cut at size two.

No crossing can pass the cut or either endpoint, and two events sharing a label cannot trade places without a triple. The closing segment keeps its order. Hence at $q=1/2$ the cyclic crossing list on each label agrees with the smooth sweep and with the polygon read across the top and back along the bottom. The total sweep may interchange events on disjoint pairs.

For example, with five labels the polygon's open exchange of 1 and 2 occurs before the fold at 8. The fifth exchange of 4 and 5 occurs at $8+2/3$. In the cosine strip the latter precedes the former, since
\[
\frac{9\pi}{16}<\arccos\!\left(\frac{1-\sqrt3}{2}\right).
\]

The inequality follows from $\sin(\pi/16)<1/4<(\sqrt3-1)/2$. This distinction leaves the individual crossing lists unchanged.

\newpage
\parthead{9}{Earlier work and contributions}

\lead{Antecedents} \href{https://webhome.cs.uvic.ca/~ruskey/Publications/VennSphere/VennSphereTwo.pdf}{Ruskey and Weston} (linked manuscript dated 2009, \S6, Fig.~7) trace the Edwards arrangement to work of Anusiak and Grünbaum. See \href{https://webhome.cs.uvic.ca/~ruskey/Publications/VennSphere/Sym4VennG.pdf}{Mamakani and Ruskey} for reflected strips and \href{https://doi.org/10.1016/j.jda.2012.04.013}{Mamakani, Myrvold and Ruskey} for adjacent swaps and prefix sets. \href{https://faculty.washington.edu/moishe/branko/BG188.Venn%20diagrams%20II.pdf}{Grünbaum's broader conjecture} (1992, II, Conjecture~4) asks for congruence without requiring convexity.

\lead{Overlap and special cases} The \href{https://www.combinatorics.org/files/Surveys/ds5/VennOtherEJC.html}{survey} credits Peter Shor via Graham, Knuth and Patashnik, \emph{Concrete Mathematics}, Ex.~1.22. Shor's rotated de Bruijn construction works for all sizes. Equal bits in a sector give a shared arc or edge, violating finiteness. The survey credits prime sizes to \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v11i1r2/pdf}{Griggs, Killian and Savage} (2004, Thm.~4), whose construction allows multiple points. Circles suffice through three. See \href{https://doi.org/10.1080/14786448008626877}{Venn's four equal ellipses} (1880, p.~7), \href{https://faculty.washington.edu/moishe/branko/BG145.Construct.VennDiagrams.pdf}{Grünbaum's five} (1984, Fig.~3), \href{https://zenodo.org/records/23650069}{John Seamons' report} of six congruent triangles (2026) and \href{https://doi.org/10.1007/s00454-007-1311-1}{Carroll, Ruskey and Weston's seven congruent quadrilaterals} (2007). \href{https://doi.org/10.1007/s00454-014-9605-6}{Mamakani and Ruskey} give simple symmetric monotone examples for eleven and thirteen.

\lead{Geometric scope} The \href{https://www.cccg.ca/proceedings/1999/c14.pdf}{convex redrawability criterion of Bultena, Grünbaum and Ruskey} concerns monotone diagrams. Redrawing curves can change their individual shapes. The requirement here is that a single convex boundary supply every copy by a rigid motion. Edwards' \href{https://www.press.jhu.edu/books/title/3270/cogwheels-mind}{\emph{Cogwheels of the Mind}} gives the broader context for the cogwheel construction. The comparison in Section~8 uses Csanády's equations directly.

\lead{Contributions and status} Joshua Wicoff directed the research. OpenAI GPT models developed the constructions and proofs, wrote the verification code and diagram instructions, compared sources, performed the mathematical and computational checks and drafted the manuscript. The checks were internal. Independent human review and historical priority remain open.

\lead{Sources for the comparison} The survey question is cited on page~1. Section~8 follows Bálint Csanády, \href{https://arxiv.org/abs/2601.06980v1}{\emph{A New Perspective on Drawing Venn Diagrams for Data Visualization}} (2026), equations (3)--(5) and (8), Figure~10(b) and Section~3.2. The formulas use his cosine drawing before nonlinear shaping. Neither the crossing sequence nor the existence of convex diagrams without congruence is claimed as new here.

\lead{Materials and license} \href{https://joshuawicoff.com/congruent-venn/}{Open Inquiry, version 1.0}, 26 December 2026. The study page links the LaTeX source, verification code, input tables and checksums. Original text and diagrams are available under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. Original code is available under the MIT license.

\href{https://orcid.org/0009-0004-8884-2305}{Joshua Wicoff \enspace\textperiodcentered\enspace Independent Researcher \enspace\textperiodcentered\enspace ORCID 0009-0004-8884-2305}
\end{document}